\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{intersectiondisplay}{22C2}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{array}
\usepackage[title]{appendix}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdfauthor={Peter Graham},pdftitle={Potts models have a discontinuous transition in high dimensions uniformly in the number of colors}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\ph}{\phi}
\newcommand{\rim}{\partial\Lambda}
\newcommand{\arm}{\leftrightarrow}
\title{Potts models have a discontinuous transition in high dimensions uniformly in the number of colors}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 16, 2026}

\begin{document}
\maketitle
\begin{abstract}
For the nearest-neighbor $q$-state Potts model on $\mathbb{Z}^d$ with integer $q\ge3$ and $d\ge10^9$, we prove that the infinite-volume normalized magnetization jumps from zero to at least $1/1000$ at the critical point, settling for $d\ge10^9$ the conjecture recorded by Duminil-Copin that the transition is discontinuous for every integer $q\ge3$.
At criticality, the cluster of the origin in the free-boundary random-cluster representation has finite expected size and the derivative of the pressure jumps, giving positive latent heat.
Biskup and Chayes proved a jump for each fixed $q$ above a $q$-dependent dimension threshold, at an inverse temperature not shown to be the critical one.
As in Biskup and Chayes's mean-field method, we use Gaussian domination, but we apply it to the indicator of a single color rather than the $(q-1)$-dimensional spin, removing the $q$-dependent factor from their bound.
Combined with a path count, this shows that whenever the origin is unlikely to connect to the boundary of some wired box, long connections are exponentially unlikely uniformly in $q$.
Two finite-volume estimates on tori are proved in Lean; the passage to infinite volume is a written proof.

This work has not yet been reviewed by experts. The proofs, Lean formalization and text were produced by AI models from OpenAI, Anthropic and Google, working under the author's direction.
\end{abstract}

\section{Introduction}

It has long been expected (see \cite{BC}) that the ferromagnetic nearest-neighbor $q$-state Potts model on $\Z^d$ undergoes a discontinuous (first-order) phase transition whenever $d\ge3$ and $q\ge3$, meaning that the magnetization and internal energy jump discontinuously at the critical inverse temperature $\beta_c$.
Duminil-Copin's lectures \cite[Conjecture~2]{DC} state the problem as: ``Prove that the phase transition of the nearest-neighbor Potts model on $\Z^d$ (with $d\ge3$) is discontinuous for any $q\ge3$.''
We prove this conjecture for every $d\ge10^9$ and every integer $q\ge3$: at $\beta_c$, the infinite-volume magnetization jumps from $0$ to at least $1/1000$, the cluster of the origin in the free random-cluster representation has finite expected size, and the internal energy density jumps (previously known in high dimension only above a $q$-dependent threshold, not shown to occur at $\beta_c$).
The key point is that reflection positivity, applied to the indicator of a single color rather than the full spin vector, yields bounds independent of $q$.

Formally, the ferromagnetic $q$-state Potts model on $\Z^d$ assigns a color in $\{0,\ldots,q-1\}$ to each site, weighting each matching nearest-neighbor pair by $e^\beta$ with no external field; its infinite-volume pressure per vertex is $P(\beta)=\lim_{l\to\infty}l^{-d}\log Z_l(\beta)$, where $Z_l(\beta)$ is the spin partition function on a cube of side $l$ (Section~\ref{sec:pressure} and Appendix~\ref{background}).
Let $\Lambda_n=[-n,n]^d\cap\Z^d$ and $\rim_n=\{x\in\Z^d:\|x\|_\infty=n\}$.
With boundary colors on $\rim_n$ pinned to color $0$, define the finite-volume normalized magnetization
\[
  m_n(\beta):=\frac{\Pr_{\Lambda_n,0}(\sigma_0=0)-1/q}{1-1/q},
\]
and set $m_*(\beta):=\lim_{n\to\infty}m_n(\beta)$.
For the Fortuin--Kasteleyn random-cluster representation \cite{FK} at $p=1-e^{-\beta}$ on $\Lambda_n$, free boundary conditions ($\xi=0$) make no boundary identifications and wired boundary conditions ($\xi=1$) identify all of $\rim_n$ to a single vertex.
Each open edge set $A$ receives weight proportional to $p^{|A|}(1-p)^{|E\setminus A|}q^{k(A)}$, where $k(A)$ is the number of connected components (counting isolated sites) after these identifications; write $\ph_p^0,\ph_p^1$ for the infinite-volume free and wired limits.
Write $\{0\arm\infty\}$ for the event that $0$ lies in an infinite open cluster, and put
\[
  \theta(p)=\ph_p^1(0\arm\infty),\qquad
  p_c=\inf\{p:\theta(p)>0\},\qquad
  \beta_c=-\log(1-p_c).
\]
The point $p_c$ is also the critical threshold for free percolation by \cite[Theorem~1.12]{DC} (an argument going back to Lebowitz and Martin-L\"of \cite{LML} for the Ising model).
Identities \eqref{ratio} and \eqref{inf} below show that the limit $m_*(\beta)$ exists and equals $\theta(1-e^{-\beta})$ for every $\beta>0$.

\begin{theorem}\label{main}
For the nearest-neighbor $q$-state Potts model on $\Z^d$ with integers $d\ge10^9$ and $q\ge3$:
\begin{enumerate}
\item[(i)] $m_*(\beta)=0$ for $\beta<\beta_c$ and $m_*(\beta_c)=\theta(p_c)\ge 1/1000$, so the magnetization jumps at $\beta_c$;
\item[(ii)] the free susceptibility $\chi^0(p_c):=\sum_{x\in\Z^d}\ph^0_{p_c}(0\arm x)$ is finite;
\item[(iii)] $P'_+(\beta_c)>P'_-(\beta_c)$, so the latent heat is positive.
\end{enumerate}
\end{theorem}

Here $P'_-(\beta_c)$ and $P'_+(\beta_c)$ are the left and right derivatives of the pressure $P$ at $\beta_c$, whose strict gap gives distinct energy densities in the free and wired states.

\subsection*{Proof overview}

Let $a_n(p)$ be the probability of an open path from the origin to $\rim_n$ in the wired box $\Lambda_n$, so $\theta(p)=\inf_n a_n(p)$.
To prove the bootstrap of Lemma~\ref{finite}(a), suppose that at some rational odds $s<t$ we have $a_n(s/(1+s))\ge 1/K$ for all $n\ge1$, while $a_n(t/(1+t))<1/1000$ for some $n$.
On large tori at odds $t$, the lower bound at $s$ forces open crossings of every fixed length $r$ to have probability bounded below uniformly in $r$ (Appendix~\ref{sketch}).
By contrast, Lemma~\ref{finite}(b) says that $a_n(p)<1/1000$ makes long crossings exponentially unlikely uniformly in $q$.
These contradict each other, proving Lemma~\ref{finite}(a); letting rational $s,t\downarrow t_c$ then gives $a_n(p_c)\ge 1/1000$ for every $n$ and hence $\theta(p_c)\ge 1/1000$.

The $q$-uniform estimate behind Lemma~\ref{finite}(b) is our main technical step.
Call a site \emph{exceptional} if it has more than $2d(1/q+1/125)$ neighbors of color~$0$.
In Biskup and Chayes's proof \cite{BC}, the single-spin space dimension $q-1$ enters the right-hand side of the mean-field bound in their Main Theorem, forcing a $q$-dependent dimension cutoff.
We avoid that factor by representing colors as coordinate unit vectors and applying Gaussian domination on odd periodic tori to the indicator $X$ of color~$0$ alone: subtracting its average over a distant grid via an explicit lattice flow $w$ with $\|w\|_2^2\le 4bz^2$ yields, for $b$ well-separated centers and $z=\lfloor d/500\rfloor$, the $q$-uniform exponential moment bound
\[
  \E e^{\beta S}\le \exp\bigl\{\beta zb\bigl(\lfloor 2d/q\rfloor+\lfloor d/100\rfloor\bigr)\bigr\},
\]
where $S$ is $z$ times the total color-$0$ neighbor count at the $b$ centers.
On the one hand, this makes $b$ simultaneous exceptional sites exponentially unlikely in $b$ and $d$, uniformly in $q$.
On the other hand, combining the single-center case with a mean-field entropy comparison yields $2dp\,e^{2d\beta/125}/q\le 0.99$, so at any nonexceptional site the expected number of ways to extend an open path by one step is at most $0.99$.
Along an open crossing, ordinary steps thus shrink the bound by $0.99$ per step, while exceptional sites are jointly rare enough that the path count can jump across each exceptional site's radius-$20$ neighborhood in one step; summing over paths gives Lemma~\ref{finite}(b).
Besides closing the contradiction for Lemma~\ref{finite}(a), Lemma~\ref{finite}(b) gives uniform decay in free boxes below $p_c$, hence $\chi^0(p_c)<\infty$, and the resulting wired--free gap at $p_c$ forces distinct edge densities and $P'_+(\beta_c)>P'_-(\beta_c)$.
Lemma~\ref{finite} is proved in Lean (Section~\ref{sec:lean}); Appendix~\ref{sketch} gives the flow construction, step-by-step sketch, and Lean module map.

\subsection*{Relation to earlier work}

Duminil-Copin's lectures list three proved regimes: large $q$ at fixed $d$, high $d$ at fixed $q$ (credited to Biskup and Chayes), and sufficiently spread-out interactions.
For each fixed $d\ge3$, the large-$q$ theory of Koteck\'y and Shlosman \cite{KS} and Laanait et al.\ \cite{LM} gives $\theta(p_c)>0$ for all sufficiently large $q$ (see Grimmett \cite[Section~5.3]{G} for this random-cluster consequence).
For fixed $q$ and $d\ge d_c(q)$, Biskup and Chayes prove jumps in magnetization and energy density at an inverse temperature $\beta_t=J_t/(2d)$ near the mean-field transition, where $J_t$ is the transition coupling of \cite[Theorem~2.1]{BC} in their normalization.
They note that $d_c(q)$ depends on $q$ (see also \cite{B}) and that $\beta_t$ is not shown to equal $\beta_c$, so their estimate below $\beta_t$ leaves open a continuous rise of the magnetization before the jump.
Theorem~\ref{main} replaces $d_c(q)$ by the uniform cutoff $10^9$ at $\beta_c$ itself; it does not exclude further jumps of $\theta$ above $p_c$, and combined with the large-$q$ regime it leaves open only finitely many integer pairs $(d,q)$ with $3\le d<10^9$ and $q$ below the $d$-dependent large-$q$ threshold, including $(3,3)$.
For sufficiently spread-out interactions, see Biskup, Chayes and Crawford \cite[Theorem 3.4]{BCC}, whose smallness conditions also depend on $q$; for Kac interactions, see Gobron and Merola \cite[Theorem 2.1]{GM}.

We follow Biskup and Chayes's method combining reflection positivity and infrared bounds with a mean-field free-energy comparison, resting on the Gaussian domination and infrared bounds of Fr\"ohlich, Simon and Spencer \cite{FSS} and the reflection positivity theory of Fr\"ohlich, Israel, Lieb and Simon \cite{FILS}.
Duminil-Copin, Raoufi and Tassion \cite[Theorem 1.2]{DRT} prove exponential decay below $p_c$, with a rate that may vanish as $p\uparrow p_c$; Lemma~\ref{finite}(b) gives the uniform bound for $\chi^0(p_c)<\infty$.

\section{Finite-volume estimates}\label{sec:finite}

For $0<p<1$, set $t=p/(1-p)$ and $\beta=\log(1+t)$.
In terms of the odds $t$, a finite random-cluster configuration $A$ on $\Lambda_n$ has weight proportional to $t^{|A|}q^{k(A)}$ under free ($\xi=0$) or wired ($\xi=1$) boundary conditions; events in a box refer to open paths not using the identifications.
Write $\ph^\xi_{n,p}$ for these box laws, and put
\[
  A_r=\{0\arm\rim_r\},\qquad a_n(p)=\ph^1_{n,p}(A_n)
  \qquad(n,r\ge1).
\]
The event $A_r$ depends only on edges in $\Lambda_r$ (stopping at the first visit to $\rim_r$).

We work on odd periodic tori $T_N=(\Z/(2N+1)\Z)^d$ so that reflections preserve the graph and fix a plane, and so that the wired box and torus share one finite model.
Represent $T_N$ by $\Lambda_N$ with seam edges joining opposite faces, lifting colors and bonds periodically to $\Z^d$.
For rational odds $t=u/v>0$ (positive integers $u,v$, giving integer weights as in the formal proof), assign each site a color in $\{0,\ldots,q-1\}$ and an open/closed indicator for each positively oriented outgoing edge; this is the Edwards--Sokal joint law \cite{ES}.
Each edge contributes $v$ if closed, $u$ if open between matching colors, and $0$ otherwise; write $\Pr_{N,p}(E)$ for the normalized configuration weight of $E$ on the unpinned torus $T_N$.

Summing over edge indicators yields the Potts spin weights times $v^{|E(T_N)|}$ (given the colors, matching bonds are open independently with probability $p$ and others are closed).
Summing over colors gives $q$ choices per cluster, reduced to one choice for clusters meeting $\rim_n$ when $\rim_n$ is pinned to color $0$, matching the wired random-cluster weights up to a common factor.
Let $M_n(t)$ be the partition sum on $T_n$ with $\rim_n$ pinned to color $0$, let $H_n(t)$ restrict $M_n(t)$ to configurations whose lift satisfies $A_n$, and write $\Pr_{\rm pinned}(E)$ for the pinned-rim probability normalized by $M_n(t)$.
Every seam edge has both endpoints pinned on $\rim_n$ and is never used before hitting $\rim_n$, so summing over seam edge indicators multiplies both $M_n(t)$ and $H_n(t)$ by $u+v$; in particular, $\Pr_{\rm pinned}$ agrees with $\Pr_{\Lambda_n,0}$ on events in $\Lambda_n$.
Since clusters missing $\rim_n$ have uniform color,
\begin{equation}\label{ratio}
 H_n(t)/M_n(t)=a_n(p),\qquad
 \Pr_{\rm pinned}(\sigma_0=0)=1/q+(1-1/q)a_n(p),
\end{equation}
whence $m_n(\beta)=a_n(p)$.

Whereas $\Lambda_n$ and $A_r$ use the $\ell^\infty$ rim, from now on distances for crossings and trees in the lift are $\ell^1$ distances.
Let $C_x(r)$ be the event that $x$ has color $0$ and an open path from $x$ reaches $\ell^1$ distance $r$ from $x$.
Put $R_j=d^2 8^j$.
To bound long crossings we decompose them hierarchically in Section~\ref{sec:susceptibility}: a path reaching distance $R_k$ contains $2^k$ short crossings of length $d^2$ starting at well-separated sites, indexed by binary trees.
A height-zero tree rooted at $x$ has leaf list $(x)$; a tree of height $j+1$ concatenates the leaf lists of two height-$j$ trees, rooted at $x$ and at some $y$ at $\ell^1$ distance $4R_j$ from $x$ (for example, $(0,4d^2 e_1)$ at height $1$), yielding a sequence of $2^{j+1}$ vertices.

\begin{lemma}[Finite-volume estimates]\label{finite}
For integers $d\ge10^9$, $q\ge3$ and positive rational odds $t=p/(1-p)$, the following hold.

(a) If for some rational odds $0<s<t$ and positive integer $K$ we have $a_n(s/(1+s))\ge1/K$ for every $n\ge1$, then $a_n(p)\ge1/1000$ for every $n\ge1$.

(b) Suppose $2dp\ge1$ and $a_n(p)<1/1000$ for some $n\ge1$. For every integer $k\ge0$, there are arbitrarily large $N>2R_k$ such that simultaneously for all height-$k$ trees rooted at $0$ with leaf list $L$,
\[
 \Pr_{N,p}\Bigl(\bigcap_{x\in L} C_x(d^2)\Bigr)
 \le 2^{-\lfloor d^2/1000\rfloor\,2^k}.
\]
\end{lemma}

\section{From boxes to the critical point}\label{sec:critical}

We use standard random-cluster properties (see \cite{DC,G} and Appendix~\ref{background}): increasing $p$ or adding boundary identifications increases the law in stochastic order, the domain Markov property sandwiches any embedded box between its free and wired laws, cylinder limits exist along every exhaustion, and $1/(2d-1)\le p_c<1$.
Finite-volume probabilities are continuous on $(0,1)$ as finite ratios with positive denominator.

For fixed $p$, $a_n(p)$ decreases in $n$ since $A_{n+1}\subset A_n$ and restriction lowers the wired law; for $n\ge r$,
\[
 \theta(p)\le\ph_p^1(A_n)\le a_n(p)\le\ph^1_{n,p}(A_r).
\]
Let $n\to\infty$ at fixed $r$, and then $r\to\infty$.
The events $A_r$ decrease to $\{0\arm\infty\}$, since $\Z^d$ is locally finite (so a cluster is infinite if and only if it meets every rim $\rim_r$). Continuity from above gives
\begin{equation}\label{inf}
 \theta(p)=\inf_{n\ge1}a_n(p).
\end{equation}
With \eqref{ratio}, this gives $m_*(\beta)=\lim_{n\to\infty}m_n(\beta)=\lim_{n\to\infty}a_n(1-e^{-\beta})=\theta(1-e^{-\beta})$ for $\beta>0$.

Put $t_c=p_c/(1-p_c)$. For every rational $t>t_c$, choose a rational $s$ strictly between $t_c$ and $t$.
Monotonicity and the definition of $p_c$ give $\theta(s/(1+s))>0$; by \eqref{inf}, an integer $K\ge 1/\theta(s/(1+s))$ satisfies the hypothesis of Lemma~\ref{finite}(a).
Hence $a_n(t/(1+t))\ge1/1000$ for every $n\ge1$.
Letting rational $t\downarrow t_c$ at fixed $n$ gives $a_n(p_c)\ge1/1000$ by continuity, hence $\theta(p_c)\ge1/1000$.
For $\beta<\beta_c$, $m_*(\beta)=\theta(1-e^{-\beta})=0$ by definition of $p_c$, while $m_*(\beta_c)=\theta(p_c)\ge1/1000$.

\section{Critical free susceptibility}\label{sec:susceptibility}

Write $D_r$ for the event that an open path from $0$ reaches $\ell^1$ distance $r$.
Take rational $p$ with $1/(2d)<p<p_c$; then the odds are rational and \eqref{inf} gives $a_n(p)<1/1000$ for some $n$.
Fix $k\ge0$ and any box $\Lambda_M$ with $M\ge R_k$, and choose a torus of Lemma~\ref{finite}(b) with $N>M$.
Because every nearest-neighbor step changes $\ell^1$ distance by $1$, stopping a path at its first visit shows that $D_{R_k}$ depends only on edges inside $\Lambda_M$.
Domain comparison and color symmetry give
\[
 \ph^0_{M,p}(D_{R_k})\le\Pr_{N,p}(D_{R_k})=q\Pr_{N,p}(C_0(R_k)).
\]

Every open path reaching $\ell^1$ distance $R_k$ contains the leaf events of some height-$k$ tree.
Indeed, given an open path starting at $x$ that reaches distance $R_{j+1}$, let $y$ be its first vertex at $\ell^1$ distance $4R_j$ from $x$: the prefix up to $y$ reaches distance $R_j$ from $x$, and by the triangle inequality the suffix reaches distance $R_j$ from $y$.
On configurations of positive weight all vertices on the path share the color of $x$, so iterating from $j=k-1$ down to $0$ yields the leaf events of a height-$k$ tree.
Each fork at scale $j+1$ has at most $(8R_j+1)^d$ choices of $y$, and there are $2^{k-j-1}$ such forks.
Using $\sum_{j\ge0}j2^{-j-1}=1$, the base-$2$ logarithm of the tree count divided by $2^k$ is at most
\[
 d\sum_{j\ge0}2^{-j-1}\log_2(9d^2 8^j)
 =d\log_2(72d^2)\le 7d+2d\log_2 d\le 7d+d^2/5000\le \lfloor d^2/1000\rfloor-1,
\]
since $\log_2 72<7$, $\log_2 d\le d/10000$ holds at $d=10^9$ and beyond by differentiation, and $7d+d^2/5000\le d^2/1000-2$ for $d\ge10^4$.
Combining this count with Lemma~\ref{finite}(b) via a union bound yields
\begin{equation}\label{decay}
 \ph^0_{M,p}(D_{R_k})\le q\,2^{-2^k}.
\end{equation}

The bound \eqref{decay} is independent of $N$ and $p$.
Since $p_c\ge1/(2d-1)>1/(2d)$, letting rational $p\uparrow p_c$ at fixed $M,k$ (by continuity) and then $M\to\infty$ at fixed $k$ (by cylinder convergence) gives $\ph^0_{p_c}(D_{R_k})\le q\,2^{-2^k}$.
Every connection to a site with $R_k\le\|x\|_1<R_{k+1}$ implies $D_{R_k}$, so
\[
 \chi^0(p_c)\le(2R_0+1)^d+
 q\sum_{k\ge0}(2R_{k+1}+1)^d\,2^{-2^k}<\infty,
\]
as successive summands have ratio at most $8^d 2^{-2^k}$. In particular $\ph^0_{p_c}(0\arm\infty)=0$.

\section{The pressure-derivative jump}\label{sec:pressure}

Let $\rho^\xi$ be the probability under $\ph_{p_c}^\xi$ that a given edge is open (by the translation and lattice symmetries of Appendix~\ref{background}, this does not depend on the edge).
Since $\ph^1_{p_c}(A_r)$ decreases to $\theta(p_c)>0$ and $\ph^0_{p_c}(A_r)$ decreases to $0$, we have $\ph^1_{p_c}(A_r)>\ph^0_{p_c}(A_r)$ for some $r$.
In each larger box, couple the free law below the wired law.
If the two configurations disagree on $A_r$, they disagree at some edge of $\Lambda_r$, and for each edge the disagreement probability is the difference of its two marginals.
Summing over edges and taking the limit at fixed $r$ gives $0<\ph^1_{p_c}(A_r)-\ph^0_{p_c}(A_r)\le |E(\Lambda_r)|(\rho^1-\rho^0)$, hence $\rho^1>\rho^0$.

For a cube of side $l$, write $P_l^\xi(\beta)$ for the logarithm of the Potts spin partition function per site with free boundary ($\xi=0$) or with the rim pinned to color $0$ ($\xi=1$).
As shown in Appendix~\ref{background}, $P_l^0(\beta)$ and $P_l^1(\beta)$ converge to a common convex, $d$-Lipschitz limit $P(\beta)$ as $l\to\infty$, and $(P_l^\xi)'(\beta)$ equals the expected number of matching edges per site.

At $\beta_c$, the probability that an edge matches is its opening probability divided by $p_c$.
For any edge at distance at least $r+1$ from the boundary, domain comparison places its finite-volume opening probability between $\rho^\xi$ and its opening probability in the radius-$r$ cube centered at one of its endpoints with the same boundary type; the latter tends to $\rho^\xi$ as $r\to\infty$ for every edge orientation.
At fixed $r$, the boundary layer has $o(l^d)$ edges and the total edge count divided by $l^d$ tends to $d$, so taking $l\to\infty$ and then $r\to\infty$ gives $(P_l^\xi)'(\beta_c)\to d\rho^\xi/p_c$.
Passing to the limit $l\to\infty$ in the finite-volume convexity inequalities
\[
 (\beta-\beta_c)(P_l^\xi)'(\beta_c)\le P_l^\xi(\beta)-P_l^\xi(\beta_c)
\]
for both boundary types, and dividing by $\beta-\beta_c$ for $\beta<\beta_c$ and $\beta>\beta_c$, gives
\[
 P'_-(\beta_c)\le d\rho^0/p_c<d\rho^1/p_c\le P'_+(\beta_c).
\]
This proves the latent heat assertion and completes the proof of Theorem~\ref{main}.

\section{Formal verification}\label{sec:lean}

The Lean proof files (Lean 4.34.0 and its standard library) are available at
\url{https://github.com/6/clank-lab/tree/potts-transition-v2/results/potts-transition};
run \texttt{cd lean \&\& lake build} from their top directory.
The axiom checks in \texttt{Challenge.lean} report only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
Sections~\ref{sec:critical}--\ref{sec:pressure} and Appendix~\ref{background} are complete written proofs; Lemma~\ref{finite} is proved in Lean, and we state the two checked theorems below (Appendix~\ref{sketch} gives an informal guide and module map).

In \texttt{Route.lean}, torus configurations on $T_N$ are enumerated without repetition and open paths are defined inductively to match finite walks in the periodic lift.
For natural numbers $d\ge10^9$ and $q\ge3$ and rational odds $t=u_t/v_t$ ($u_t,v_t>0$), let $W_{t,N}(E)$ (Lean: \texttt{sumWeights}) be the total configuration weight of event $E$ on $T_N$.
Then $M_n(t)$ restricts $W_{t,n}$ to configurations pinning $\rim_n$ to color~$0$ (Lean: \texttt{pins}), and $H_n(t)$ (Lean: \texttt{reach}) further requires an open path from $0$ to $\rim_n$.
The first theorem checked in \texttt{Challenge.lean}, \texttt{Potts.FlowTest.wired} (\texttt{MoveProof.lean}), is
\[
\begin{aligned}
 &\forall s,t,\quad u_s v_t<u_t v_s \ \Longrightarrow\\
 &\quad (\exists K,\ \forall n\ge1,\ M_n(s)\le K H_n(s))
 \ \Longrightarrow\ (\forall n\ge1,\ M_n(t)\le1000 H_n(t)).
\end{aligned}
\]
By \eqref{ratio}, and since the all-closed configuration has positive weight, this is Lemma~\ref{finite}(a).

Let $\mathcal L_k$ be the set of leaf lists (Lean: \texttt{Leaves}) of height-$k$ trees rooted at $0$; the event $C_x(r)$ is formalized as \texttt{crossing}.
The second theorem, \texttt{Potts.FlowTest.leaf\_bound} (\texttt{Leaf.lean}), is
\[
\begin{aligned}
 &\forall t,\quad (\exists n\ge1,\ 1000 H_n(t)<M_n(t))\ \Longrightarrow\
 u_t+v_t\le2du_t\ \Longrightarrow\\
 &\quad \forall k,c,\ \exists N\ge c,\quad 2d^2 8^k<N\quad\text{and}\quad
 \forall L\in\mathcal L_k,\\
 &\qquad (2^{\lfloor d^2/1000\rfloor})^{|L|}\,
 W_{t,N}\Bigl(\bigcap_{x\in L} C_x(d^2)\Bigr)\le W_{t,N}(\mathrm{True}).
\end{aligned}
\]
Here $u_t+v_t\le2du_t$ means $2dp\ge1$, and natural-number division rounds down. Dividing by $W_{t,N}(\mathrm{True})$ gives $\Pr_{N,p}$, and induction on concatenation gives $|L|=2^k$; this proves Lemma~\ref{finite}(b).

\begin{appendices}
\section{Proof sketch for the finite-volume estimates}\label{sketch}

The table maps each step of the sketches of Lemma~\ref{finite}(a) and~(b) below to its Lean theorems and files.

\medskip\noindent
{\scriptsize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.26\textwidth}>{\raggedright\arraybackslash}p{0.70\textwidth}@{}}
Step & Lean theorem and file\\ \hline
Wired box to torus (part~(a)) & \texttt{Potts.rimTransfer} (\texttt{Rim.lean}), \texttt{Potts.orderedTransfer} (\texttt{Growth.lean}), \texttt{Potts.FlowTest.wired} (\texttt{MoveProof.lean})\\
Consequences of a small wired probability & \texttt{Potts.Transfer.interiorCancellation} (\texttt{TransferCancel.lean}), \texttt{Potts.Conditioning.past} (\texttt{Past.lean})\\
Gaussian domination & \texttt{Potts.Cut.reflect} (\texttt{Reflection.lean}), \texttt{Potts.Cut.maximize} (\texttt{Mirrors.lean})\\
Cost of centering & \texttt{Potts.FlowTest.triangle}, \texttt{transport\_of\_layers} (\texttt{FlowLayers.lean}); \texttt{fee\_early}, \texttt{fee\_grow}, \texttt{fee\_end} (\texttt{MoveFees.lean}); \texttt{start\_six} (\texttt{MoveStart.lean}); \texttt{dyadic} (\texttt{MoveDyadic.lean}); \texttt{finish\_cost} (\texttt{MoveFinish.lean}); \texttt{delivery}, \texttt{transports} (\texttt{MoveProof.lean}); \texttt{compensated} (\texttt{FlowTest.lean})\\
Cost of a step & \texttt{Potts.Pressure.branch} (\texttt{StarPressure.lean}), \texttt{Potts.siteLaw} (\texttt{Slice.lean}), \texttt{Potts.deleteTests} (\texttt{Deletion.lean})\\
Skipping exceptional neighborhoods & \texttt{Potts.paid} (\texttt{PackTilt.lean}), \texttt{Potts.descriptions} (\texttt{Describe.lean}), \texttt{Potts.skipCostWeak} (\texttt{Tilt.lean}), \texttt{Potts.pathsAt} (\texttt{Paths.lean}), \texttt{Potts.FlowTest.leaf\_bound} (\texttt{Leaf.lean})
\end{tabular}}
\medskip

\paragraph{Wired box to torus (part~(a)).}
We show that $B:=q\Pr_{N,p}(C_0(r))\ge 1/(2K)$ for each fixed $r$ and all sufficiently large $N$; if $a_n(p)<1/1000$ for some $n$, then part~(b) and the tree count of Section~\ref{sec:susceptibility} make $B$ arbitrarily small at $r=R_k$, a contradiction.
By color symmetry, $B$ is the crossing probability without the color condition.
Place $J$ disjoint radius-$r$ balls on a regular grid inside $\Lambda_M$, with $J$ of order $M^d$.
At odds $s$, pin $\rim_M$ to color $0$; each ball is crossed with probability at least $1/K$, since the pinned-rim law dominates the restriction of the wired box of radius $3M$ centered at the ball's center.
Choose an integer $h>0$ with $1+1/h\le t/s$, and for each ball form the factor $h$ plus the indicator that the ball is crossed.
By positive association, the expectation of the product of these factors under the pinned law is at least $(h+1/K)^J$.
Removing the pins costs at most $q^{|\rim_M|}$, since each cluster touching $\rim_M$ has color $0$ with probability $1/q$.
Weighting the unpinned torus law at $s$ by any subproduct of these factors multiplies the conditional odds of each bond by at most $1+1/h$ (as the balls are disjoint), so by the monotone coupling of Appendix~\ref{background} the tilted law is dominated by the torus law at $t$.
Adding the factors one by one gives
\[
 (h+1/K)^J\le q^{|\rim_M|}(h+B)^J.
\]
Since $|\rim_M|/J\to0$ as $M\to\infty$, choosing $M$ large and then $N$ large proves $B\ge 1/(2K)$.
Counting simple paths of length $r$ gives $B\le (2dp)^r$; since $B\ge 1/(2K)$ for every $r$ while $(2dp)^r\to0$ whenever $2dp<1$, we obtain $2dp\ge1$, which is the hypothesis of (b), completing the contradiction.

\paragraph{Consequences of a small wired probability.}
Fix a radius $n$ with $a_n(p)<1/1000$ under the hypotheses of Lemma~\ref{finite}(b).
Given the colors outside the interior of a translated copy of $\Lambda_n$, its center has color $0$ with probability at most $1/q+1/1000$: only the rim colors matter, and given them the bonds inside have the wired law conditioned on the decreasing event that no open path joins rim sites of distinct colors, which by positive association can only lower the probability of reaching the rim; \eqref{ratio} then gives the bound.
Recall that $x$ is exceptional if the number $\nu_x$ of its color-$0$ neighbors exceeds $2d(1/q+1/125)$.
Choose $b\ge1$ centers at pairwise distance $>20$, each within distance $d^2$ of a leaf, with at most $d^2$ centers in each leaf ball.
Let $X$ be the indicator field of color $0$, set $z=\lfloor d/500\rfloor$, $S=z\sum_x \nu_x$ (summed over the centers), and $F=2dbz$.
The coefficients of $X$ in $S$ form a measure of total mass $F$, called the source; we subtract $F$ times the average $\bar X$ over a grid of $G$ sites, spaced $2n+3$ apart, whose radius-$n$ boxes lie inside the torus cell.

\paragraph{Gaussian domination.}
Write $\E$ for expectation on the unpinned torus, and let $w$ be a signed flow on positively oriented edges carrying the source to equal shares on the grid.
With $\nabla X$ equal to tail value minus head value on each edge,
\[
 S-F\bar X=\langle w,\nabla X\rangle,\qquad
 \E e^{\beta(S-F\bar X)}\le e^{\beta\|w\|_2^2/2}.
\]
This is the Gaussian domination argument of \cite{FSS,FILS}.
Represent colors by coordinate unit vectors so that, up to a constant, the spin energy is half the squared norm of their differences along edges; project $w$ onto gradients, subtract this gradient in coordinate $0$, and expand the square.
The shifted partition sum is at most the unshifted one.
Indeed, fix the finite set of real values attained by the given shift field on the torus, so there are finitely many candidate shift configurations taking values in that set; choose one maximizing the shifted partition sum, and among tied maximizers choose one with the fewest disagreeing edges (edges whose endpoints carry different shift values).
If any disagreeing edge existed, reflecting the odd torus across the fixed plane cutting that edge yields two symmetrized shifts whose partition sums satisfy $Z^2\le Z_1 Z_2$ by Cauchy--Schwarz and conditional positive semidefiniteness of the Gaussian cut kernel.
Thus both reflected shifts also maximize the partition sum, and because the cut edges disappear in both reflections, at least one of them has strictly fewer disagreeing edges, a contradiction; hence the maximizer is constant.

\paragraph{Cost of centering.}
To control the Gaussian cost linearly in $b$, we construct $w$ from the centers' neighbors to the grid in three stages (split, dilute, translate) achieving $\|w\|_2^2\le 4bz^2$, which lies well inside the margin $\|w\|_2^2\le 32bz^2/5$ used by the Lean moment bound.
Write $\Phi=4bz^2$.
Layers with squared $\ell^2$ norms at most $f_j^2\Phi$, where we call $f_j$ the layer \emph{fee}, combine by the $\ell^2$ triangle inequality to $\|w\|_2^2\le (\sum_j f_j)^2\Phi$; at each move, the squared $\ell^2$ norm is at most the total moving mass times the maximum absolute load on any edge.
In the \emph{split} stage, split the mass at each neighbor six times, each time along a fresh positive axis while leaving six unused coordinate axes for the next stage; call the sequence of axes chosen across the splits a \emph{history}.
At split $k$ at least $d-12$ axis choices remain, and at most $(k+1)!$ histories reach a given directed edge (the starting center is unique and the displacement determines the axes used).
The first split has total mass $2dbz$ and peak load $z/(d-12)$, giving squared norm at most $\frac{2d}{d-12}bz^2\le(4/5)^2\Phi$, while each of the five remaining splits has peak at most $720z/(d-12)^2$, giving fee at most $1/100$ each and $85/100$ in all.
In the \emph{dilute} stage, doubling a grid of side $\sigma=2^j$ along the six unused axes reduces the maximum load per edge at fee $3/(100\sigma)$, telescoping over $j$ to less than $6/100$.
In the \emph{translate} stage, once $\sigma^3\ge 20dbQ$ (where $Q$ bounds the step count per history), translating and stretching all $2db(d-12)^6$ histories to the common grid costs total fee $1/20$.
The total fee is $85/100+6/100+5/100=96/100\le1$, yielding $\|w\|_2^2\le 4bz^2\le 32bz^2/5$.
Revealing the grid colors one at a time, the conditional bound above, comparison with independent indicators and Chebyshev's inequality give $\Pr(\bar X>1/q+0.0011)=O(1/G)$.
Using $S\le F$ on that tail event and Gaussian domination elsewhere, since $3.2z+0.0022d\le0.0086d$, sufficiently large grids yield
\[
 \E e^{\beta S}\le
 \exp\{\beta zb(\lfloor2d/q\rfloor+\lfloor d/100\rfloor)\}.
\]
At fixed height there are finitely many sets of centers, allowing one common arbitrarily large torus with a grid for each set.
The integer Lean proof rounds the subtracted grid average and bounds the positive part, with the slack between $4bz^2$ and $32bz^2/5$ absorbing the rounding error.

\paragraph{Cost of a step.}
Applying the same moment bound to a single center and every color (possibly on another torus) gives
\[
 2dp\,e^{2d\beta/125}/q\le0.99 .
\]
For $e^{2d\beta}<q$, use $p\le\beta$ directly.
Otherwise, sum the one-site moments over the $q$ colors and apply Jensen's inequality: the expected maximum number of same-color neighbors is at most $\lfloor2d/q\rfloor+\lfloor d/100\rfloor+(\log q)/(\beta z)$, and each matching edge is counted twice, so the expected fraction of matching edges is at most $59/174$ for $q=3$ and $7/27$ for $q\ge4$.
Compare the entropy upper bound $\log Z\le |V|\log q+\beta\E|E_{\rm match}|$ with a trial law: the product law with weights $(4,1,1)$ for $q=3$ (entropy $\log 3-(\log 2)/3$, match probability $1/2$), and a constant configuration for $q\ge4$.
Writing $D=2d\beta$, this gives $D(1/2-59/174)\le 2(\log 2)/3$ for $q=3$ and $D(1-7/27)\le 2\log q$ for $q\ge4$; substitution gives $De^{D/125}/q\le 0.99$ (decreasing in $q$ for $q\ge4$).
Given the colors, each specified open edge of a simple path costs $p$; at a nonexceptional starting site $x$, convexity gives $\sum_{c=0}^{q-1} e^{\beta \nu_x(c)}\ge qe^{2d\beta/q}$, so conditionally on the colors outside $x$, site $x$ has color $0$ with probability at most $e^{2d\beta/125}/q$.
In a recorded path sequence, we condition on all other nonexceptional starting sites having color~$0$ and on all recorded centers being exceptional.
Changing the color of $x$ from $0$ to another color can only decrease the number of color-$0$ neighbors of every other site, so every other nonexceptional bound remains satisfied, while the recorded exceptional centers lie at distance $>20$ from $x$ and are unaffected.
Hence we can delete the nonexceptional starting-site conditions one by one, paying at most $2dp\,e^{2d\beta/125}/q\le 0.99$ per ordinary step until only the exceptional-center event remains.

\paragraph{Skipping exceptional neighborhoods.}
By the moment estimate and $\beta\ge p\ge 1/(2d)$,
\[
 \Pr_{N,p}(\text{all }b\text{ centers exceptional})
 \le 2^{-b\lfloor d/500000\rfloor}
\]
(Lean proves the stronger rate $2^{-b\lfloor d/125000\rfloor}$; the weaker exponent $\lfloor d/500000\rfloor$ suffices below).
Follow a simple crossing from each leaf until it first reaches distance $d^2$; the fork distances and geometric growth of $R_j$ keep the leaf balls more than $20$ apart.
If a remaining path vertex within distance $20$ of the current site is exceptional, record it as a center and skip to the vertex after the last visit to its radius-$20$ ball (or stop if the endpoint lies inside), advancing distance by at most $41$; otherwise record one ordinary step (distance $+1$).
Stop recording once the sum of recorded step budgets reaches $d^2$ for each leaf; the recorded centers then satisfy the packing conditions and stay farther than $20$ from all recorded starts of ordinary steps.
A skip has at most $(2d)^{43}$ choices for center and destination (distances at most $20$ and then $21$). With $\lambda=1000/999$,
\[
 1000(2d)^{43}\le2^{\lfloor d/500000\rfloor},
 \qquad 0.99\lambda+0.001\lambda^{41}<1.
\]
Weighting each choice by $\lambda$ to the power of its step budget, the sum of the ordinary-step and neighborhood-skip weights is at most $1$; induction on remaining step budgets bounds the sum over all recorded path sequences by $\lambda^{-d^2|L|}\le 2^{-\lfloor d^2/1000\rfloor|L|}$.

\section{Random-cluster comparisons and pressure}\label{background}

For $q\ge1$ on a finite graph, an edge is open with conditional probability $p$ if its endpoints are connected through the remaining edges and boundary identifications, and $t/(t+q)$ otherwise \cite[Theorem~3.4]{G}, which increases with $p$, the remaining edges, and the identifications.
By the single-edge comparison criterion \cite[Lemma~1.5 and Theorem~1.6]{DC} (see also \cite[Theorems~3.1 and~3.2]{G}), finite random-cluster measures satisfy positive association (FKG), monotonicity in $p$ and boundary identifications, comparison with independent bond percolation at $p$ and $t/(t+q)$, and monotone coupling (in particular, the ordered coupling of $\ph^0_{n,p}$ below $\ph^1_{n,p}$ used in Section~\ref{sec:pressure}).
The same single-edge criterion \cite[Lemma~1.5]{DC} applies to the product tilt in Appendix~\ref{sketch}: weighting the torus law at $s$ by any subproduct of the disjoint-ball factors multiplies the conditional odds of each edge by at most $1+1/h\le t/s$, so at equal exterior configurations its conditional opening probability is bounded above by that of the torus law at $t$, which increases with the exterior configuration; hence the tilted law is stochastically dominated by the torus law at $t$.

By the domain Markov property and boundary comparison \cite[Section~1.2.1 and Theorem~1.6]{DC}, restricting a larger box or torus to the edges of an embedded box induces a random partition of its rim from the external edges, so the restriction lies between the free and wired box laws.
The infinite-volume limits $\ph_p^0,\ph_p^1$ exist independently of the exhausting sequence of boxes and inherit stochastic comparison and translation invariance \cite[Proposition~1.8 and Lemma~1.11]{DC}, \cite[Theorem~3.6]{G}; since the cubes $\Lambda_n$ are invariant under coordinate permutations and sign flips, $\ph_p^0$ and $\ph_p^1$ also inherit all lattice symmetries.
For the lower bound $p_c\ge 1/(2d-1)$ used in Section~\ref{sec:susceptibility}, comparison with independent bond percolation at $p$ \cite[Theorem~3.2]{G} bounds the probability of a simple open path of length $r$ from the origin by $2d(2d-1)^{r-1}p^r$, which vanishes as $r\to\infty$ when $p<1/(2d-1)$; the upper bound $p_c<1$ is \cite[Theorem~4.1]{G}.

For the pressure in Section~\ref{sec:pressure}, tile a cube of side $l$ by disjoint cubes of side $r$, leaving $o(l^d)$ sites uncovered for fixed $r$ as $l\to\infty$.
Dropping the edges between cubes and all edges touching leftover sites omits at most $dl^d/r+o(l^d)$ edges; each dropped factor lies between $1$ and $e^\beta$ for $\beta\ge0$, and isolated sites contribute $q$ each. Hence
\[
 P_r^0(\beta)\le\liminf_l P_l^0(\beta)\le\limsup_l P_l^0(\beta)
 \le P_r^0(\beta)+d\beta/r.
\]
The pressures lie between $\log q$ and $\log q+d\beta$ for free boxes, so letting $r\to\infty$ proves that $P(\beta)=\lim_l P_l^0(\beta)$ exists.
Recoloring the $b_l$ rim sites to $0$ is a map with at most $q^{b_l}$ preimages of each image and changes at most $2db_l$ factors, so $|P_l^1(\beta)-P_l^0(\beta)|\le b_l(\log q+2d\beta)/l^d\to0$.
Their common limit $P$ is convex and $d$-Lipschitz, because each finite-volume function has first derivative equal to the mean number of matching edges per site and second derivative equal to its variance divided by the volume.

\end{appendices}

\end{document}